\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.13in,right=1.13in,top=1.1in,bottom=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,microtype,xcolor}
\definecolor{deepblue}{RGB}{20,68,109}
\usepackage[colorlinks=true,linkcolor=deepblue,citecolor=deepblue,urlcolor=deepblue,
  pdftitle={Inscribed squares from annular crossings with relative angular error},
  pdfauthor={Chendi Lin}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\repo}{https://github.com/ChendiDotLin/annular-square-pegs/tree/v1.0.0}
\allowdisplaybreaks[1]
\title{\bfseries Inscribed squares from annular crossings\\[3pt] with relative angular error}
\author{Chendi Lin\quad{\small\href{https://orcid.org/0009-0001-8922-5649}{ORCID iD 0009-0001-8922-5649}}}
\date{26 December 2026 \quad $\cdot$ \quad Preprint \quad $\cdot$ \quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\begin{abstract}
We give a finite criterion for a collection of plane paths to contain
an inscribed square on one of its members. Each path crosses a thin
annulus. Its lifted angle follows a nondecreasing function of squared
radius to within a fixed fraction of a local increment. Both radius
and angle may reverse direction, and the centre may change from one
annulus to the next. We require crossings only where the local increment is large and the
next outward increment is at most a prescribed fraction of it. Starting
at such a scale, failure to find a square forces the ratio of consecutive
increments to decrease by a uniform amount at each inward step. We deduce a criterion for
growth along a sequence tending to zero. We also construct disjoint
simple arcs that meet the criterion while excluding two earlier local
tests even after a change of centre. The main existence theorems are
formalised in Lean~4.
\end{abstract}

\section{The crossing criterion}\label{sec:main}

How accurately must a path follow a spiral to force a square? An
absolute bound on the error in the polar angle permits a fixed number
of extra turns. We allow the number of extra turns to increase with the
angular change across the annulus. The comparison is made at every
visit to a given radius. A path may cross that radius many times, so
there need be no way of following the path continuously as a function
of radius.

We identify the plane with $\mathbb C$. A square in a set $S$ consists
of the four points $p,p+v,p+iv,p+v+iv$ in $S$, with $v\ne0$. We
impose no order on the visits to its vertices. We use radians except
where turns are specified. Throughout, $x$ measures \emph{squared}
radius. Fix
\[
 d=10^{-5},\qquad q=1+d,\qquad \ell=1-6d,\qquad b=1+6d .
\]
For a real function $f$ on $(0,\infty)$ put $H(x)=f(qx)-f(x)$.
Given $0<R<1$, $M\ge1$ and $B\ge2$, call $x>0$ a \emph{drop} if
\begin{equation}\label{eq:drop}
 H(x)\ge BM,\qquad H(qx)\le R H(x).
\end{equation}

\begin{definition}[Crossing]\label{def:cross}
At a drop $x$, the function $f$ must be continuous and nondecreasing
on $[\ell x,bx]$. A crossing for $f$ at $x$ consists of $c\in\mathbb C$,
$y\in\mathbb R$ and a path $\gamma(t)=c+r(t)e^{i\theta(t)}$ with
$r,\theta$ real and continuous on a compact interval $[u,v]$, such that
\begin{align}
 r(u)^2&\le\ell x,\qquad r(v)^2\ge bx,\label{eq:end}\\
 r(t)^2\in[\ell x,bx]\quad&\Longrightarrow\quad
 r(t)>0,\qquad
 |\theta(t)-y-f(r(t)^2)|\le H(x)/M .\label{eq:error}
\end{align}
The regularity of $f$ on this interval is part of the crossing
hypothesis. Write $P_x$ for the image of the times with
$r(t)^2\in[\ell x,bx]$. A square at this crossing is called
\emph{localised} if its vertices are in $P_x$ and its centre $p_*$ and
circumradius $\rho$ satisfy, with $U=\sqrt{bx}$,
\begin{equation}\label{eq:size}
 |p_*-c|<U/1000,\qquad 999U/1000\le\rho\le U .
\end{equation}
\end{definition}

\begin{theorem}[Finite sequence of annuli]\label{thm:finite}
For each $0<R<1$ there exist $M\ge1$ and an integer $N\ge1$ with
the following property. Take any $B\ge2$, $f$ and $x_0>0$. Put
$x_j=x_0q^{-j}$ for $0\le j\le N$. Suppose $x_0$ is a drop and
at each index $j$ for which $x_j$ is a drop we are given a crossing
for $f$ at $x_j$. Then at one such index the given crossing contains
a localised square.
\end{theorem}

A single comparison function is used throughout. The paths, their
centres and the offsets $y$ can be chosen independently. In particular
the paths need never meet. If a particular $x_j$ fails \eqref{eq:drop},
no information on a path at that index is required. The proof gives
existence of $M,N$ by compactness and gives no useful numerical
values for them.

\begin{theorem}[Growth at a sequence of scales]\label{thm:main}
For $\alpha>0$ take $R=q^{-\alpha}$ and $M$ as in
Theorem~\ref{thm:finite}. Let $B\ge2$, $z>0$ and assume
\begin{equation}\label{eq:growth}
 \sup_{z\le t\le q^2 z}|f(t)|<\infty,\qquad
 \limsup_{t\downarrow0}t^\alpha(-f(t))=+\infty .
\end{equation}
Suppose a crossing is given at every drop $x\in(0,z]$. Then a
localised square occurs at one of those crossings.
\end{theorem}

For example $f(x)=-1/x$ gives $H(x)=(1-1/q)/x$ and
$H(qx)/H(x)=1/q$. With $R=q^{-1/2}$, every sufficiently small
scale is a drop. Section~\ref{sec:folded} gives an example where even
the best monotone fit about the specified centre has unbounded angular
error on the crossings. An error of order $H(x)/M$ is essential there.

\subsection{Relation to earlier results}

The equality of the sums of squared distances to opposite vertices
is the British flag identity. Its use for spirals goes back at least
to Fabian \cite{Fabian}. The notes of zzstoatzz \cite{Notes,Phase}
develop a method that compares angular phases and a radial defect.
It allows several independent paths. The notes also discuss compactness
and exceptional profiles for squared radius as a function of angle.
Their explicit degree test \cite[Proposition~2]{Notes} uses an interval
of angular tracking whose length is large relative to its error.

Jandhyala \cite[Section~14]{Jandhyala} works in the inverse direction,
taking angle as a function of affine squared radius. His strict-passage
identity and affine or logarithmic classification are central to the
present argument. In particular \cite[Lemma~14.2]{Jandhyala} can
already be applied to a nonconstant locally uniform limiting profile
without a turning bound. A power bound on turning enters the growth
argument in \cite[Lemma~14.3]{Jandhyala}. His results cover prescribed
rectangles as well as squares.

The issue here is how to obtain compactness when a crossing need not
give any continuous choice of angle as a function of radius. We derive
increment inequalities for the comparison function directly from four
subpaths. The inequalities give compactness under a hypothetical
failure of a uniform estimate. The strict ratio inequality for the
limiting profiles then forces termination after finitely many scales.
Proposition~\ref{prop:folded} separates the crossing hypotheses from
the two explicit local tests above. It leaves open the reach of other
degree arguments. All our conclusions concern sets with the stated
crossings. The general square peg problem for Jordan curves is outside
the scope of these results.
\section{Transferring an angular increment between four arcs}
\label{sec:transfer}

The two diagonals of a square have equal sums of squared distances from
the origin. In a thin annulus we can reverse this calculation. A balanced
quadruple of radii specifies a square up to rotation once we choose the
larger of two possible circumradii. We will align three of its vertices
with prescribed arcs while varying the rotation. If the fourth vertex
never aligns, its angular error stays in a single interval of length
\(2\pi\).

\subsection{Continuation in a box}

Write \(\Delta=[-1,1]\). We use the following form of Browder's
continuation theorem \cite{SolanSolan}. We include the argument to make
explicit the role of weak inequalities on the boundary.

\begin{lemma}[Continuation]\label{lem:box-continuation}
Let \(H\geq 0\) and let
\(F:[0,H]\times\Delta^n\to\mathbb R^n\) be continuous.
For each coordinate \(j\), assume that \(F_j\leq 0\) on \(t_j=-1\)
and \(F_j\geq 0\) on \(t_j=1\). The zero set of \(F\) contains a compact
connected subset whose projection onto the first coordinate is \([0,H]\).
\end{lemma}

\begin{proof}
First recall the Poincar\'e--Miranda argument on a rectangular box \(Q\)
with nonempty interior. If a continuous vector field \(G\) satisfies the
corresponding face inequalities, Brouwer's fixed point theorem applied
to \(t\mapsto P_Q(t-G(t))\) gives a zero of \(G\), where \(P_Q\) clips
each coordinate to its interval. At a fixed point, an interior coordinate
forces the corresponding component of \(G\) to vanish. At either endpoint,
the clipping inequality and the face inequality force the same conclusion.

Apply this argument on each slice to see that the compact zero set \(Z\)
meets both end faces. If \(H=0\), take a singleton. For \(H>0\) denote
the faces of the full box \(Q=[0,H]\times\Delta^n\) by
\(E_0=\{0\}\times\Delta^n\) and \(E_H=\{H\}\times\Delta^n\).

For every \(\varepsilon>0\) there is a finite chain in \(Z\) from \(E_0\)
to \(E_H\) with each step shorter than \(\varepsilon\). Indeed, let \(A\)
be the set reachable from \(Z\cap E_0\) by such chains. Both \(A\) and
\(Z\setminus A\) are relatively open, so both are compact. If no chain
reaches \(E_H\), the compact sets \(A\cup E_0\) and
\((Z\setminus A)\cup E_H\) are disjoint. The function
\[
 g(z)=\operatorname{dist}(z,A\cup E_0)-
       \operatorname{dist}\bigl(z,(Z\setminus A)\cup E_H\bigr)
\]
is strictly negative on the first set and strictly positive on the
second. The face inequalities for \((g,F)\) on \(Q\) give a common zero,
contradicting \(g\ne 0\) on \(Z\).

For chains of step less than \(1/k\), pass to a subsequence along which
the starting points converge to \(p\in Z\cap E_0\). For each \(m\geq 1\)
the set \(K_m\) reachable from \(p\) in \(Z\) with steps shorter than
\(1/m\) is compact and meets \(E_H\), by adjoining \(p\) to a sufficiently
late chain. The sets \(K_m\) decrease, so \(K=\bigcap_m K_m\) meets both
faces. If \(K\) were the union of two disjoint nonempty compact sets,
choose open neighbourhoods of them a positive distance apart. Compactness
and nesting put \(K_m\) in their union for all sufficiently large \(m\).
Every point of \(K_m\) is reachable from \(p\) by a chain inside \(K_m\).
Once \(1/m\) is smaller than the separation, this is impossible.
Thus \(K\) is connected, and its projection contains the whole interval.
\end{proof}

\subsection{Alignment and the missing vertex}

\begin{lemma}[Three-arc transfer]\label{lem:transfer}
Let \(U>0\). For \(j=0,1,2,3\), let
\(r_j,\theta_j:\Delta\to\mathbb R\) be continuous, with
\[
 0<r_j(s),\qquad
 \frac{999}{1000}U^2\leq r_j(s)^2\leq U^2 \quad (s\in\Delta).
\]
Write
\[
 \Gamma_j(s)=r_j(s)e^{\mathrm i\theta_j(s)},\qquad
 S=\bigcup_{j=0}^3\Gamma_j(\Delta),\qquad
 B(t)=r_0(t_0)^2+r_1(t_1)^2-r_2(t_2)^2-r_3(t_3)^2 .
\]
The arcs may coincide. Assume \(B(t)\leq 0\) on the face \(t_0=-1\)
of \(\Delta^4\) and \(B(t)\geq 0\) on the face \(t_0=1\).
Suppose that \(S\) contains no four vertices of a square with centre
of modulus less than \(U/1000\) and circumradius in
\([999U/1000,U]\).

Let \(H\geq 0\) and \(c_1,c_2,c_3\in\mathbb R\) satisfy
\[
 \theta_j(-1)+5\leq c_j,\qquad c_j+H+5\leq\theta_j(1)
 \qquad (j=1,2,3).
\]
There exist \(v,w\in\Delta^4\) with \(B(v)=B(w)=0\) such that
\begin{align*}
 |\theta_j(v_j)-c_j|&\leq 5,\qquad
 |\theta_j(w_j)-(c_j+H)|\leq 5 \qquad (j=1,2,3),\\
 |\theta_0(w_0)-\theta_0(v_0)-H|&<8 .
\end{align*}
\end{lemma}

\begin{proof}
Put \((\eta_0,\eta_1,\eta_2,\eta_3)=(1,-1,\mathrm i,-\mathrm i)\).
For \(t\in\Delta^4\), write \(x_j=r_j(t_j)^2\) and set
\[
 m=\frac{x_0+x_1}{2},\qquad
 a=\frac{(x_0-x_1)+\mathrm i(x_2-x_3)}4,\qquad
 D=\left(\frac{m+\sqrt{m^2-4|a|^2}}{2}\right)^{1/2},\qquad
 C=\frac{a}{D}.
\]
These expressions are continuous throughout the box, including points
where \(B(t)\ne 0\). Indeed, \(m\geq 999U^2/1000\) and
\(|a|\leq\sqrt{2}\,U^2/4000\), so \(m>2|a|\) and \(D^2\geq m/2\).
Consequently \(|C|<U/1000\), and the quadratic equation for \(D^2\)
gives
\[
 D^2=m-|C|^2 > (999/1000)^2 U^2,\qquad D\leq U .
\]
If \(B(t)=0\), then \(m=(x_2+x_3)/2\) as well. Expanding
\[
 |C+D\eta_j|^2=m+2\operatorname{Re}(a\overline{\eta_j})
\]
now gives \(x_j\) for each \(j\). The four points \(C+D\eta_j\)
form a square with circumradius \(D>0\).

To rotate this square using its zeroth vertex as reference, define
\[
 b_j(t)=\arg(D+\overline{\eta_j}C),\qquad
 \psi_j(t)=b_j(t)-b_0(t),
\]
where the argument takes values in \((-\pi/2,\pi/2)\).
The real parts are greater than \(998U/1000\), and the absolute values
of the imaginary parts are less than \(U/1000\). Hence the functions
are continuous, \(|b_j|<1/998\), \(|\psi_j|<1\), and \(\psi_0=0\).
On \(B(t)=0\), rotating by \(\lambda-b_0(t)\) gives the exact identity
\begin{equation}\label{eq:aligned-square}
 e^{\mathrm i(\lambda-b_0(t))}(C+D\eta_j)
 =r_j(t_j)\eta_j e^{\mathrm i(\lambda+\psi_j(t))}.
\end{equation}

For \(j=1,2,3\), choose a lift \(\beta_j\) with
\(e^{\mathrm i\beta_j}=\eta_j\) and \(|\beta_j-c_j|\leq\pi\).
On \([0,H]\times\Delta^4\), set
\[
 F_0(\lambda,t)=B(t),\qquad
 F_j(\lambda,t)=\theta_j(t_j)-\beta_j-\lambda-\psi_j(t)
 \quad (j=1,2,3).
\]
On \(t_j=-1\) the latter components are at most \(-5+\pi+1<0\),
and on \(t_j=1\) they are at least \(5-\pi-1>0\).
Lemma~\ref{lem:box-continuation} supplies a compact connected set of
zeros \(K\) meeting both end faces.

For every \((\lambda,t)\in K\), the last three points in
\eqref{eq:aligned-square} equal \(\Gamma_j(t_j)\), \(j=1,2,3\).
If \(\lambda-\theta_0(t_0)\in 2\pi\mathbb Z\), the remaining point
equals \(\Gamma_0(t_0)\). Rotation preserves the modulus of the centre
and the circumradius, so this would give a forbidden square.
By connectedness, \(\lambda-\theta_0(t_0)\) stays in a single component
of \(\mathbb R\setminus 2\pi\mathbb Z\) on \(K\).
Choose \((0,v),(H,w)\in K\). Then
\[
 \left|H-\bigl(\theta_0(w_0)-\theta_0(v_0)\bigr)\right|<2\pi<8.
\]
At the same two points, \(F_j=0\) gives the asserted endpoint errors,
each bounded by \(\pi+1<5\).
\end{proof}
\section{Estimates on one crossing}\label{sec:estimates}

We use squared radius as the spatial coordinate. Put \(I=[\ell,b]\),
where \(\ell=1-6d\), \(b=1+6d\) and \(d=10^{-5}\).
In particular \(\ell>(999/1000)b\). Call a continuous nondecreasing
\(g:I\to\mathbb R\) \emph{admissible} if there are \(L\ge2\) and a
continuous path \(r(s)e^{i\theta(s)}\), with continuous real \(r,\theta\),
crossing from \(r^2\le\ell\) to \(r^2\ge b\), such that
\begin{equation}\label{eq:admissible}
 r(s)^2\in I\quad\Longrightarrow\quad
 r(s)>0,\qquad |\theta(s)-L g(r(s)^2)|\le L ,
\end{equation}
and the part of its image with \(r^2\in I\) contains no square as in
Lemma~\ref{lem:transfer} with \(U=\sqrt b\). Throughout the paper, containing
a square means containing its four vertices.

For \(s\le t\) in \(I\) write \(\mu[s,t]=g(t)-g(s)\).
If \([s,t]\subset I\), a subpath crosses from squared radius \(s\) to
squared radius \(t\) while staying in \([s,t]\). Indeed take the first
hit of \(t\) and the last preceding hit of \(s\), using a constant path
if \(s=t\). This choice may be made independently for different intervals.

\begin{lemma}[Four intervals]\label{lem:read}
Let \(g\) be admissible. Suppose \(I_j=[s_j,t_j]\subset I\) for
\(0\le j\le3\), with
\[
 s_0+t_1\le s_2+s_3,\qquad t_2+t_3\le t_0+s_1 .
\]
If \(H\ge0\) and \(g(s_j)+5\le c_j\le g(t_j)-H-5\) for \(1\le j\le3\),
there exist \(v_j,w_j\in I_j\) such that
\[
 v_0+v_1=v_2+v_3,\qquad w_0+w_1=w_2+w_3,
\]
\[
 |g(v_j)-c_j|,\ |g(w_j)-c_j-H|\le5 \quad(1\le j\le3),
 \qquad |g(w_0)-g(v_0)-H|<8.
\]
\end{lemma}

\begin{proof}
Use the four subpaths above. Their squared radii give the required
face inequalities, and the angular margins for \(Lc_j,LH\) are at
least \(4L\ge 8\). Apply Lemma~\ref{lem:transfer}, taking \(v_j,w_j\)
to be the resulting squared radii. Division by \(L\) and
\eqref{eq:admissible} give errors at most \(1+5/L\) in the last three
coordinates and less than \(2+8/L\) for the change in the first.
\end{proof}

Throughout the rest of this section we assume that \(g\) is admissible.

\begin{lemma}[Reflection]\label{lem:reflect}
Suppose \([s,t],[u,v],[2s-v,2t-u]\subset I\). Then
\begin{equation}\label{eq:reflect}
 \min\{\mu[s,t],\mu[u,v]\}\le\mu[2s-v,2t-u]+32 .
\end{equation}
In addition, if \(a\in[u,v]\), \(0\le H\le\mu[s,t]-10\) and
\[
 g(u)+5\le C,\qquad C+5<g(a)<C+H-5,\qquad C+H+5\le g(v),
\]
then \(g(2t-a)-g(2s-a)>H-8\).
\end{lemma}

\begin{proof}
Use \(I_0=[2s-v,2t-u]\), \(I_1=[u,v]\) and \(I_2=I_3=[s,t]\).
For the first assertion, let \(m\) be the minimum on the left. If
\(m\le10\) the claim holds. Otherwise take \(H=m-10\) and the lowest
allowed \(c_j\) in Lemma~\ref{lem:read}. In fact this gives \(m-18\)
as a strict lower bound for the right-hand increment.
For the second assertion take \(c_1=C\) and
\(c_2=c_3=g(s)+5\). Monotonicity forces \(v_1<a<w_1\). The two balance
relations give \(v_0\ge 2s-a\), \(w_0\le 2t-a\), as required.
\end{proof}

\begin{lemma}[Interior contraction]\label{lem:contract}
Suppose \([2x-y,2y-x]\subset[A,B]\subset I\) and \(x\le y\). Then
\begin{equation}\label{eq:contract}
 3\mu[x,y]\le 2\mu[A,B]+200 .
\end{equation}
\end{lemma}
\begin{proof}
Write \(D=\mu[x,y]\). For \(D\le 200\) use \(\mu[A,B]\ge D\).
Otherwise choose \(p,t\in[x,y]\) with \(g(p)=g(x)+11\),
\(g(t)=g(y)-11\). We have \(p<t\). Set \(m=(p+t)/2\) and \(H=D/2-21\).
At least one of the two increments on \([p,m],[m,t]\) is at least
\(D/2-11=H+10\).

If it is the first, apply the second assertion of Lemma~\ref{lem:reflect}
to \([p,m],[x,y]\), with \(a=t\), \(C=g(t)-H+6\). This gives
\(g(p)-g(2p-t)>H-8\). In the other case use \([m,t],[x,y]\),
\(a=p\), \(C=g(p)-6\), obtaining \(g(2t-p)-g(t)>H-8\).
The reflected intervals lie in \([A,B]\) by hypothesis.
In either case the increment outside \([x,y]\) is greater than
\(H-19=D/2-40\), which implies \eqref{eq:contract}.
\end{proof}

\begin{lemma}[Adjacent intervals]\label{lem:adjacent}
For \(s>0\) and \([x-4s,x+4s]\subset I\),
\begin{align}
 \mu[x-s,x]&\le 4\mu[x,x+4s]+264,\label{eq:adjacent}\\
 \mu[x,x+s]&\le 4\mu[x-4s,x]+264.\nonumber
\end{align}
Consequently
\begin{equation}\label{eq:outer}
 \mu[1-2d,1+3d]\le 6561\mu[1,1+d]+500000 .
\end{equation}
\end{lemma}

\begin{proof}
Let \(X=\mu[x-s,x]\), \(Y=\mu[x,x+4s]\), \(Z=\mu[x-4s,x-2s]\).
The reflection estimate gives \(\min(X,Z)\le Y+32\).
If \(X>Y+32\), apply \eqref{eq:contract} to the inner interval
\([x-2s,x]\) in \([x-4s,x+2s]\). Subtracting twice the inner increment
gives \(X\le2(Z+Y)+200\le4Y+264\). The reflected argument, with
\([x,x+s]\) and \([x+2s,x+4s]\) as the two input intervals in
\eqref{eq:reflect}, proves the other inequality.

If \([z-3s,z+3s]\subset I\), apply the two bounds at \(z-s,z+s\)
with step \(s/2\) and add the central increment. This yields
\[
 \mu[z-3s/2,z+3s/2]\le 9\mu[z-s,z+s]+528 .
\]
Starting at \(z=1+d/2,\ s=d/2\), use this four times, multiplying \(s\)
by \(3/2\) at each step. The largest required half-width is
\(81d/16\), and the final interval contains \([1-2d,1+3d]\).
This proves \eqref{eq:outer}.
\end{proof}
\section{Rigidity of a normalised crossing}\label{sec:rigidity}

Here we prove the compactness needed to use a profile argument. The
measure of a large angular change in this section is its increment on
\([1,q]\), without reference to angular speed along the path.

\begin{proposition}\label{prop:limit}
Let \(g_n\) be admissible with \(A_n=g_n(q)-g_n(1)\to\infty\). Set
\[
 F_n(t)=\frac{g_n(t)-g_n(1)}{A_n},\qquad J=(1-2d,1+3d).
\]
After dropping finitely many terms, a subsequence converges locally
uniformly on \(J\) to a continuous strictly increasing \(F\). On
\(K=[1/q,q^2]\subset J\), either \(F\) is affine or
\[
 F(t)=a+c\log|t-s|,\qquad c\ne0,\quad s\notin K .
\]
\end{proposition}

\begin{proof}
\emph{Compactness.}
By \eqref{eq:outer}, the total increment on \(\overline J\) after
normalisation is at most \(6561+500000/A_n\), and \(F_n(1)=0\).
For an interval \(D\), let \(3D\) denote the concentric interval of
triple length. As long as \(3^kD\subset\overline J\), iterating
\eqref{eq:contract} gives
\[
 \operatorname{osc}_D F_n\le
 (2/3)^k(6561+500000/A_n)+200/A_n .
\]
On any compact subinterval of \(J\) one can first choose \(k\) large
and then \(D\) short enough for this estimate. The finitely many
remaining functions are uniformly continuous there. Arzel\`a--Ascoli
and a diagonal extraction give a continuous nondecreasing limit with
\(F(1)=0\) and \(F(q)=1\).
If \(F\) were constant on a nontrivial interval, take a maximal such
interval. At any endpoint in \(J\), \eqref{eq:adjacent} in the limit,
with its additive term now zero, extends the interval across that
endpoint. This would make \(F\) constant throughout \(J\).

\emph{Reflection of equal increments.}
Suppose \(a<a'\), \(c<c'\) in \(J\), with
\[
 F(a')-F(a)=F(c')-F(c)=h>0,\qquad [2a-c',2a'-c]\subset J.
\]
Then
\begin{equation}\label{eq:identity}
 F(2a'-c')-F(2a-c)=h.
\end{equation}
Indeed use the four intervals
\([2a-c',2a'-c],[c,c'],[a,a'],[a,a']\) in Lemma~\ref{lem:read}.
Take \(H_n\) to be the smaller of the two input increments of \(g_n\)
minus 10, and \(c_j=g_n(s_j)+5\). We have \(H_n/A_n\to h\).
The normalised endpoint errors tend to zero. By strict increase and
uniform convergence on these intervals, the three initial readings
converge to \(c,a,a\) in squared radius and the final ones to \(c',a',a'\).
The balance identities give the corresponding limits \(2a-c,2a'-c'\)
in slot zero. Its two-sided error bound proves \eqref{eq:identity}.
This is the monotone form of the strict-passage identity of
\cite[Lemma~14.1]{Jandhyala}. The four independent subpaths above
allow a passage through the annulus to revisit the same radius.

\emph{Classification.}
We give a short proof for strictly increasing limits. Choose a compact
interval \(K'\subset J\) with \(K\) in its interior. For all sufficiently
small \(h>0\), the map
\(T_h(t)=F^{-1}(F(t)+h)\) is defined on \(K'\) and tends uniformly to
the identity there as \(h\downarrow0\). For all \(a,c\in K'\) sufficiently
close, the reflected interval
\([2a-T_h(c),2T_h(a)-c]\) lies in \(J\). The required closeness and the
upper bound on \(h\) can be chosen uniformly using the distance from
\(K'\) to the boundary of \(J\).
Applying \eqref{eq:identity} yields
\[
 T_h(2a-c)=2T_h(a)-T_h(c)
 \quad\text{whenever also }2a-c\in K'.
\]
Thus \(T_h\) preserves midpoints on each sufficiently short subinterval.
Continuity, dyadic subdivision and overlap show
\(T_h(t)=A_h t+B_h\) on \(K'\), with \(A_h>0\).

Shrink the range \(0\le h\le h_0\) so that \(T_h(K)\subset K'\).
The coefficients depend continuously on \(h\). Composition on \(K\)
gives
\[
 A_{h+k}=A_hA_k,\qquad B_{h+k}=A_hB_k+B_h
 \quad (h,k\ge0,\ h+k\le h_0).
\]
Commutation also gives \((A_h-1)B_k=(A_k-1)B_h\) for all \(h,k\le h_0\):
both compositions on \(K\) are defined and have the same \(F\)-value.
If all slopes equal one, then \(B_h=\beta h\) by continuity and local
additivity. Here \(\beta>0\) and subdivision in the \(F\)-coordinate
makes \(F\) affine on \(K\). Otherwise all \(T_h\) have a common fixed
point \(s\) as affine maps, and \(A_h=e^{\lambda h}\), \(\lambda\ne0\),
by local additivity of \(\log A_h\). Since \(T_h(t)>t\) on \(K\)
for \(h>0\), \(s\notin K\). Subdividing the interval between any two
\(F\)-values in \(F(K)\) into steps of size at most \(h_0\) gives
\[
 \log|t_2-s|-\log|t_1-s|=\lambda(F(t_2)-F(t_1)).
\]
This proves the assertion.
\end{proof}

\begin{lemma}[Strict ratio inequality]\label{lem:ratio}
For a limit in Proposition~\ref{prop:limit}, set
\(U=F(1)-F(1/q)\), \(V=F(q^2)-F(q)\). If \(V<1\), then \(UV>1\).
\end{lemma}
\begin{proof}
An increasing affine function gives \(V=q\). A logarithm with pole
to the right of \(K\) is increasing and convex, giving \(V\ge q\).
For a pole \(s<1/q\) we have \(c>0\). If \(s\le0\), the derivative
of \(F(e^t)\) is nondecreasing, so \(V\ge1\).
Thus \(0<s<1/q\). For \(0<z<1\) write
\[
 P(z)=\log(q-z)-\log(1-z)=\int_1^q\frac{dt}{t-z}.
\]
Then \(U=cP(qs)\), \(1=cP(s)\), \(V=cP(s/q)\). For every \(t\in[1,q]\),
\[
 (t-qs)(t-s/q)=(t-s)^2-ts(q-1)^2/q<(t-s)^2 .
\]
All factors are positive. Integrating the strict inequality between
the reciprocal middle factor and the geometric mean of the other
two reciprocals, then using Cauchy--Schwarz, gives
\(P(s)^2<P(qs)P(s/q)\).
\end{proof}

\begin{proposition}[Uniform gain]\label{prop:gain}
Fix \(0<R<1\). There are \(M\ge1\) and \(\varepsilon>0\) such that
every admissible \(g\) with \(A=g(q)-g(1)\ge M\) satisfies
\[
 V=\frac{g(q^2)-g(q)}{A}\le R
 \quad\Longrightarrow\quad
 V>\varepsilon,\quad
 U=\frac{g(1)-g(1/q)}{A}>0,\quad UV>1+\varepsilon .
\]
\end{proposition}
\begin{proof}
Otherwise for \(M=n\) and \(\varepsilon=1/n\) choose violating profiles.
Proposition~\ref{prop:limit} supplies a subsequence on which both ratios
converge. The limit has \(0<V\le R<1\), \(U>0\) and \(UV>1\) by
Lemma~\ref{lem:ratio}, a contradiction.
\end{proof}
\section{Choosing a scale}\label{sec:descent}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Choose $M,\varepsilon$ from Proposition~\ref{prop:gain}. Enlarging $M$
preserves that proposition. Take
\[
 \delta=\frac{\varepsilon^2}{1+\varepsilon},\qquad
 N\in\mathbb N,\quad N\delta>R .
\]
Suppose none of the given crossings contains a localised square.
At a drop $x$ put $L=H(x)/M\ge B$ and
\[
 g(t)=\frac{f(tx)-f(x)}{L},\qquad t\in I .
\]
Translate the crossing by $-c$, rotate by $-(y+f(x))$ and divide
lengths by $\sqrt{x}$. Conditions \eqref{eq:end}--\eqref{eq:error}
give \eqref{eq:admissible}. A square of the type excluded in the
definition of admissibility would scale back to one satisfying
\eqref{eq:size}. Thus $g$ is admissible and $g(q)-g(1)=M$.

The two ratios in Proposition~\ref{prop:gain} are precisely
\[
 V(x)=\frac{H(qx)}{H(x)}\le R,\qquad U(x)=\frac{H(x/q)}{H(x)} .
\]
In particular $V(x)>\varepsilon$ and $U(x)V(x)>1+\varepsilon$.
Since $V(x)<1$ we have $H(x/q)>H(x)$, and
\begin{equation}\label{eq:decrease}
 V(x/q)=\frac1{U(x)}<\frac{V(x)}{1+\varepsilon}
 < V(x)-\delta .
\end{equation}
Consequently the next inward scale is again a drop. Starting from
$x_0$, we reach $x_N$ with $V(x_N)<R-N\delta<0$. But the given
crossing there implies $V(x_N)>\varepsilon$, a contradiction.
\end{proof}

\begin{corollary}[One crossing]\label{cor:single}
For $0<R<1$ and all sufficiently large $M$, suppose a crossing is given
at a drop $x$. Write $V(t)=H(qt)/H(t)$ whenever $H(t)\ne0$. If
$H(x/q)>0$ and $V(x)\le V(x/q)$, this one crossing contains a
localised square.
\end{corollary}
\begin{proof}
The argument up to \eqref{eq:decrease} uses just the crossing at $x$.
In the absence of the square it gives $V(x/q)<V(x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We show that \eqref{eq:growth} forces at least one drop in $(0,z]$.
Theorem~\ref{thm:finite} will then apply starting at that drop, since
all subsequent scales stay below $z$.

Suppose there is no drop. Take $K\ge0$ bounding $|f|$ on $[z,q^2z]$
and set $C=(qz)^\alpha(2K+BM)$. We claim that
\[
 t^\alpha H(t)\le C\qquad (0<t\le qz).
\]
This holds on $[z,qz]$. At smaller $t$ either $H(t)<BM$ or
$H(qt)>q^{-\alpha}H(t)$, whence $t^\alpha H(t)<(qt)^\alpha H(qt)$.
Iteration up to the first scale at least $z$ proves the claim.
For $D(t)=t^\alpha(-f(t))$ we now have
\[
 D(t)=t^\alpha H(t)+R D(qt)\le C+R D(qt)
 \qquad (0<t<z).
\]
Stopping at the same outer scale gives
$D(t)\le C/(1-R)+(qz)^\alpha K$, contrary to \eqref{eq:growth}.
\end{proof}

\subsection{Radial graphs and angular reversals}

Let $\theta:(0,z]\to\mathbb R$ be continuous. Consider
\[
 G=\{c+\sqrt t\,e^{i\theta(t)}:0<t\le z\},\qquad
 f(t)=\min_{t\le u\le z}\theta(u).
\]
The minimum exists, is nondecreasing in $t$, and is continuous on
$(0,z]$. Indeed, for $s<t$ the increment $f(t)-f(s)$ is zero if
a minimiser for $s$ lies in $[t,z]$. Otherwise it is at most the
oscillation of $\theta$ on $[s,t]$. Values of $f$ above $z$ can be
set equal to $\theta(z)$.

\begin{corollary}[Reversal at a drop]\label{cor:excursion}
Suppose $\limsup_{t\downarrow0}t^\alpha(-\theta(t))=+\infty$ for
some $\alpha>0$. Choose $R,M$ as in Theorem~\ref{thm:main}. If $G$
contains no square, then for every $B\ge2$ and $a>0$ there is a
drop $x\le\min(a,z/b)$ for $f$, and there are $t\in[\ell x,bx]$ and
$u\in[t,z]$ with
\[
 \theta(t)-\theta(u)>H(x)/M .
\]
\end{corollary}

\begin{proof}
Take $z'=\min(a,z/b)$. The growth condition holds for $f\le\theta$
near zero, and $q^2z'<z$. If the conclusion fails, every drop below
or at $z'$ gives a crossing by restricting the graph to $[\ell x,bx]$.
Indeed $0\le\theta(t)-f(t)\le H(x)/M$ there, by taking a minimiser
$u$ in the statement. Apply Theorem~\ref{thm:main}.
\end{proof}

\begin{corollary}[One-sided bound]\label{cor:integrable}
Suppose that for some $D\ge0$,
\[
 \theta(t)-\theta(u)\le D\qquad(0<t\le u\le z)
\]
or that the same holds for $-\theta$. If $G$ contains no square,
then $t^\alpha\theta(t)\to0$ as $t\downarrow0$ for every $\alpha>0$.
In particular $\int_0^z|\theta(t)|\,dt<\infty$. If the integral
diverges, every tail of the graph contains a square.
\end{corollary}

\begin{proof}
Reflection allows us to use the displayed orientation. We have
$\theta(t)\le\theta(z)+D$. For any $\alpha>0$ apply
Corollary~\ref{cor:excursion} with exponent $\alpha/2$ and
$B=\max(2,D)$. A reversal as in that corollary is impossible since
$H(x)/M\ge B$. Thus $t^{\alpha/2}(-\theta(t))$ is bounded above near
zero. The two bounds give the limit. Taking $\alpha=1/2$ proves
integrability. Divergence persists under restriction to any
$(0,z']$ with $0<z'\le z$, giving the last assertion.
\end{proof}

This last conclusion concerns the measure $dt$ in squared radius,
or $2r\,dr$ in radius. Our main distinction from the spiral results
in \cite{Notes,Jandhyala} lies in the finite crossing hypothesis,
which need not arise from any one radial graph.
\section{Separated arcs with folds at many scales}
\label{sec:folded}

For a test of the crossing hypotheses we construct a compact set whose
nontrivial components are simple arcs. The splitting into components
prevents an infinite spiral from running through the set. We also need
an obstruction to \emph{local} tests, since such tests could use shorter
arcs and change the centre at each scale. The example below obstructs two
specific tests, including their use after arbitrary continuous changes
of parameter.

\begin{proposition}\label{prop:folded}
Let $f(x)=-1/x$, $\alpha=1/2$, $R=q^{-1/2}$ and $B\ge2$.
For any sufficiently large fixed error denominator $M$, one can take
$x_0>0$ small enough, set $x_j=x_0q^{-j}$ for $j\geq 0$,
and construct disjoint compact simple arcs $P_j$ with
centres $c_j$ such that the following statements hold.
\begin{enumerate}
\item $P_j$ provides the prescribed crossings at every scale
$x\in[x_j,qx_j]$. Each of these crossings contains a localised square.
\item About $c_j$, on any subarc crossing the indicated annulus,
the best uniform error in fitting a monotone function of squared radius
to the lifted angle is at least a positive constant times $H(x)/M$.
The constant is independent of $j$.
\item Put $S=\{0\}\cup\bigcup_{j\geq0}P_j$. This compact set admits no
phase box as in \cite[Proposition~2]{Notes} and no nonconstant
limiting profile in the affine squared-radius scheme of
\cite[(20), Lemma~14.2]{Jandhyala}. Both exclusions allow arbitrary
centres.
\end{enumerate}
\end{proposition}

\subsection{A finite folding construction}

We use a version of the classical crooked maps from the theory of the
pseudo-arc, cf.\ \cite[Section~2]{CincOprocha}. We include the construction
to specify both its error and its behaviour under changes of parameter.
Call a continuous real function $U$ on an interval $\varepsilon$-crooked
if for all $s<t$ there are $s\leq a\leq d\leq t$ with
\[
 |U(a)-U(t)|\leq\varepsilon,\qquad
 |U(d)-U(s)|\leq\varepsilon.
\]
Reversing the parameter preserves this property. Precomposition by
any continuous interval map preserves it as well. Indeed, while going
from the first endpoint value of the inner map to the second, the map
visits any two intermediate parameters in their prescribed traversal
order. Postcomposition by an $L$-Lipschitz function multiplies the error
bound by $L$.

For any $A<B$ and $\varepsilon>0$ there is a piecewise linear
$\varepsilon$-crooked map of $[0,1]$ onto $[A,B]$, with respective
endpoint values $A,B$. By rescaling it suffices to construct
$1$-crooked paths from $0$ to $N$ in $[0,N]$ for every positive
integer $N$. For $N\leq2$ use a straight path and take both intermediate
parameters at the midpoint. For $N\geq3$ concatenate the earlier paths,
translated or reversed as required, on the three ranges
\[
 0\longrightarrow N-1,\qquad N-1\longrightarrow 1,\qquad
 1\longrightarrow N .
\]
For two parameters in adjacent pieces, one of the two pieces contains
a subpassage between their values in the required order. This follows
by considering which endpoint value is larger and using the extremum
at the join. Apply induction on that piece. If the parameters belong
to the first and last pieces, write $p,r$ for their values in order.
When $p>r$, the middle piece contains a passage from $p$ to $r$ and
induction applies. When $p\leq r$, that piece visits $\min(r,N-1)$
and then $\max(p,1)$, giving the required intermediate values.
Figure~\ref{fig:folds} shows the first case in which all three pieces
contain a reversal.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(334,92)(-16,-16)
\color{black!23}\linethickness{0.35pt}
\multiput(0,0)(0,12){6}{\line(1,0){306}}
\color{black!85}
\put(-7,0){\makebox(0,0){$0$}}
\put(-7,12){\makebox(0,0){$1$}}
\put(-7,48){\makebox(0,0){$4$}}
\put(-7,60){\makebox(0,0){$5$}}
\put(306,-10){\makebox(0,0){$1$}}
\put(153,-10){\makebox(0,0){$t$}}
\put(0,-10){\makebox(0,0){$0$}}
\color{deepblue}\linethickness{1.2pt}
\put(0,0){\line(3,4){18}}
\put(18,24){\line(3,-2){18}}
\put(36,12){\line(3,4){18}}
\put(54,36){\line(3,-4){18}}
\put(72,12){\line(3,4){18}}
\put(90,36){\line(3,-2){18}}
\put(108,24){\line(3,4){18}}
\color{red!75!black}
\put(126,48){\line(3,-4){18}}
\put(144,24){\line(3,2){18}}
\put(162,36){\line(3,-4){18}}
\color{deepblue}
\put(180,12){\line(3,4){18}}
\put(198,36){\line(3,-2){18}}
\put(216,24){\line(3,4){18}}
\put(234,48){\line(3,-4){18}}
\put(252,24){\line(3,4){18}}
\put(270,48){\line(3,-2){18}}
\put(288,36){\line(3,4){18}}
\put(0,0){\circle*{3.5}}\put(306,60){\circle*{3.5}}
\put(126,48){\circle*{4}}\put(180,12){\circle*{4}}
\end{picture}
\caption{A $1$-crooked map from $0$ to $5$. The middle piece
runs from $4$ back to $1$. Each of the three pieces repeats the
construction on a shorter range.}
\label{fig:folds}
\end{figure}

\subsection{The arcs and the size of the errors}

In this section we measure lifts in turns, writing
$E(t)=\exp(2\pi i t)$. Set $\eta=1/20$ and write
\[
 A_j=\frac{H(qx_j)}{8\pi M},\qquad
 W_j(u)=u+\log\!\big(\max\{\exp(-A_j),2\operatorname{dist}(u,\mathbb Z)\}\big).
\]
The logarithmic troughs have depth $A_j$ and the function is Lipschitz
with constant $L_j=1+2\exp(A_j)$. Let $U_j$ be an
$(\eta/L_j)$-crooked piecewise linear path from the left to the right
endpoint of
\[
 I_j=\left[-\frac{1}{2\pi\ell x_j},-\frac{1}{2\pi bqx_j}\right],
\]
with image $I_j$. Define
\[
 r(u)=(-2\pi u)^{-1/2}\quad(u<0),\qquad
 c_j=\frac{8\sqrt{x_j}}{1-q^{-1/2}},
\]
\[
 \gamma_j(t)=c_j+r(U_j(t))E\big(W_j(U_j(t))+\eta t\big),
 \quad 0\leq t\leq1 .
\]
Take $P_j=\gamma_j([0,1])$. Equal radii force equal values of $U_j$.
Equality of two points then forces $\eta$ times the difference of their
parameters to be an integer, proving injectivity. The containing discs
of radii $\sqrt{bqx_j}$ are disjoint since
$c_j-c_{j+1}=8\sqrt{x_j}$. They approach $0$. Thus $S$ is compact,
each $P_j$ is relatively open and closed in $S$, and every nonconstant
continuous path in $S$ lies in one $P_j$.
In fact every square in $S$ lies in one component. Otherwise let $j$
be the smallest index represented by its vertices. Its horizontal span
is at least $(8-2\sqrt{bq})\sqrt{x_j}$ and its vertical span at most
$2\sqrt{bq}\sqrt{x_j}$. This contradicts equality of the two spans
under a quarter turn about the centre of the square.

For $x_j\leq x\leq qx_j$ the squared radius goes from at most
$\ell x$ to at least $bx$. One can restrict to the interval from the
last hit of $\ell x$ before the first hit of $bx$, up to that first hit.
At squared radius $y$ the identity $2\pi U_j(t)=f(y)$ gives an angular
error in radians bounded by
\[
 2\pi(A_j+\eta)=\frac{H(qx_j)}{4M}+2\pi\eta
 \leq \frac{H(x)}M,
\]
once $x_0$ is small. Here $H(x)=(1-1/q)/x$,
$H(qx)=H(x)/q$ and $x^{1/2}(-f(x))\to+\infty$.
Take $x_0$ so small that $H(qx_0)\ge BM$.
Thus all the indicated scales are drops.

For this particular $f$ we can use Corollary~\ref{cor:single}
at each crossing separately. The ratio $V(x)=1/q<R$ is unchanged
when $x$ is replaced by $x/q$. This proves the first assertion for all
sufficiently large $M$.

Every crossing in the stated range visits the three values
$k-1/2,k,k+1/2$ of $U_j$ for some integer $k$, since the interval
of $U_j$-values corresponding to $[\ell x,bx]$ has length tending
uniformly to infinity as $x_0$ decreases. In increasing order of
squared radius the respective angular readings in turns are
\[
 k-1/2+e_1,\qquad k-A_j+e_2,\qquad k+1/2+e_3,
 \qquad 0\leq e_i\leq\eta.
\]
Thus even if the reference function and the angular offset are chosen
afresh on each arc, the uniform error for either direction of
monotonicity is at least $(A_j-1/2-\eta)/2$ turns. Taking $x_0$ small
enough makes this at least $A_j/4$ turns, or $H(x)/(16q M)$ radians.

\subsection{Changing the centre}

Fix one arc and suppress the index $j$. Write $U=U_j$, $W=W_j$,
$L=L_j$ and $c=c_j$. On any parameter interval avoiding a point $C$,
let $w$ be a continuous lift in turns of the direction of $\gamma-C$.
There is an $L$-Lipschitz function $V$ such that
\begin{equation}\label{eq:folded-lift}
 \operatorname{osc}\big(w-V\circ U\big)\leq 3/2 .
\end{equation}
For $C=c$ take $V=W$. Otherwise write $C=c+\rho E(\beta)$ with
$\rho>0$, set $u_*=-1/(2\pi\rho^2)$, and use
\[
 V(u)=
 \begin{cases}
  0 & u\leq u_*,\\
  W(u)-W(u_*) & u\geq u_*.
 \end{cases}
\]
The formula for $W$ defines it on the whole real line, so the
definition works even if $u_*$ is outside the range of $U$.

Here are the details of the lift, including the possible change of
branch. Put $d(t)=W(u_*)+\eta t-\beta$. For a complex number in the
open right half-plane let $\operatorname{arg}_0$ denote its argument in
$(-1/4,1/4)$ turns. Put $u=U(t)$ and $a=W(u)+\eta t$. Use the following
preliminary lifts on the two regions
\[
\begin{aligned}
 w_o &= a+\operatorname{arg}_0\big(1-(\rho/r(u))E(\beta-a)\big)
 &&\text{if }r(u)\geq\rho,\\
 w_i &= \beta+\lfloor d(t)\rfloor+1/2+
 \operatorname{arg}_0\big(1-(r(u)/\rho)E(a-\beta)\big)
 &&\text{if }r(u)\leq\rho .
\end{aligned}
\]
The arguments have positive real part, since $\gamma(t)\ne C$.
At equality of the radii, $d(t)$ is not integral and both choices
equal $\beta+\lfloor d(t)\rfloor+1/4+\{d(t)\}/2$, where braces
denote fractional part. Thus repeated crossings of the comparison
circle cause no branch changes.

As $d$ is increasing with range of length at most $\eta$, it can
reach at most one integer $m$. If it does so while $r(u)<\rho$,
subtract one from \emph{both} choices from that instant onwards.
This removes the only possible jump. The resulting lift is continuous
and differs from $w$ by a constant integer.
After subtracting $\beta+V(u)$, the two preliminary expressions are
within $1/4$ of $d(t)$ and $\lfloor d(t)\rfloor+1/2$, respectively.
If no integer is reached, these central values lie in a common
unit interval. If $m$ is reached outside the comparison circle,
they lie in $[m-1/2,m+1/2]$. In the case of the jump correction the
corrected central values lie in $[m-1,m]$. This proves
\eqref{eq:folded-lift}.

\subsection{Exclusion of the phase boxes}

Any nonconstant path in $S$ has the form $\gamma_j\circ p$ with $p$
continuous, by injectivity and compactness. Suppose it avoids $C$
and write $w$ for its angular lift in turns about $C$. By applying
\eqref{eq:folded-lift} on the image interval of $p$ and then
composing with $p$, we see that $w$ differs from an $\eta$-crooked
function by a function of oscillation at most $3/2$. This holds
also for $-w$. In particular, for every $s<t$ there are
$s\leq a\leq d\leq t$ such that
\begin{equation}\label{eq:folded-return}
 w(t)-w(s)\leq w(a)-w(d)+3+2\eta .
\end{equation}
Both comparisons with the crooked function cost at most
$3/2+\eta$.

Suppose $|w(v)-v-\lambda|\leq D$ throughout a parameter interval of
length $T$, with $\lambda$ constant. Taking its endpoints in
\eqref{eq:folded-return} gives
\[
 T\leq 4D+3+2\eta .
\]
In \cite[Proposition~2]{Notes} the ball of three parameter offsets
has radius $R>(3/2)\sqrt{3}+2\sqrt{3}D$. Even a single one of the
three offsets, with the base parameter fixed, requires an interval
of length $2R>4D+3+2\eta$. This rules out the proposed box before
one tests the signs of the radial defect. The same obstruction
applies to the four-arc variant described in \cite[Section~5.4]{Notes}.
It holds for either angular orientation and for continuous paths
that retrace portions of an arc.

There is also no uniform angular tracking bound of the comparable-scale
type in \cite[(25)]{Jandhyala} for the full natural crossings.
Indeed, suppose the squared radii about $c_j$ are approximated by a
positive function $F$ with $|r^2/F-1|\leq 1/4$. The ratio of any two
values of $F$ is at most $5bq/(3\ell)<2$. Thus the bound
$|w(v)-w(u)-(v-u)|\leq D$ for $u\leq v$ with $F(u)\leq2F(v)$
would hold on the entire parameter interval. It would give the
preceding bound on $T$ and hence a bound on the angular range
depending only on $D$. The actual ranges tend to infinity, by
taking integer values of $U_j$ near the two ends of the crossing.
This argument also applies to a reparametrization making the
crossing in either direction.

\subsection{Exclusion of affine squared-radius profiles}

We claim that on every subarc on which the distance to a point $C$
is monotone, the oscillation of any continuous angular lift about
$C$ is less than three turns, provided the subarc avoids $C$.
Let $[m,n]$ be the range of $U$ there, and put
$\varepsilon=\eta/L$. By applying crookedness between parameters
attaining its minimum and maximum, we find that every level in
$(m+\varepsilon,n-\varepsilon)$ is attained at least twice.
Indeed, the three consecutive passages go from one extremum to
within $\varepsilon$ of the other, back to within $\varepsilon$ of
the first, and on to the other extremum. We may reverse the traversal
in this argument.

If $C=c$, monotonicity already gives $n-m\leq 2\varepsilon$.
For $C\ne c$ write $C=c+\rho E(\beta)$ as before.
Suppose the oscillation of $W$ on $[m,n]$ exceeded $1+2\eta$.
Removing a length $\varepsilon$ at each end would leave oscillation
greater than one, by the Lipschitz bound. Thus there are two levels
$u_+,u_-$ in the remaining open interval with
$W(u_\pm)-\beta\equiv\pm1/4\pmod{1}$. At visits to a fixed level $u$
the squared distance to $C$ is
\[
 r(u)^2+\rho^2-2r(u)\rho
 \cos\big(2\pi(W(u)-\beta+\eta t)\big).
\]
As a function of $t\in[0,1]$ this expression is strictly increasing
at level $u_+$ and strictly decreasing at level $u_-$. The repeated
visits to both levels contradict monotonicity. Consequently in all
cases $\operatorname{osc}_{[m,n]} W\leq 1+2\eta$.
Clipping to $V$ cannot increase this oscillation. By
\eqref{eq:folded-lift} the lift oscillates by at most $5/2+2\eta<3$.

For the test in \cite[(20)]{Jandhyala}, restrict the parameter
to any compact interval in the proposed open domain. The squared
radius is positive affine, so the distance is monotone.
If the affine function is nonconstant, the selected path is injective
and traverses its subarc in order. If it is constant, the entire
image subarc has constant distance. The lift bound applies in either
case, even with a new centre at each index. After division by the
normalizing factors tending to infinity, every locally uniform
limiting angle profile is constant. This proves
Proposition~\ref{prop:folded}.

\subsection{What happens if the folds are discarded?}

One might try to replace each arc by the underlying radial graph,
dropping both the crooked traversal and the term $\eta t$, and then
transfer a square from that graph. Even on the auxiliary graph, the
affine squared-radius test about the natural centre gives only
constant continuous limits. Here is the reason for using logarithmic
troughs in the example.

On a fixed nondegenerate compact interval $K$ let $y_n(v)$ be affine
with values in $[\ell x_{j_n},bqx_{j_n}]$, and set
\[
 u_n(v)=-1/(2\pi y_n(v)).
\]
Suppose $(W_{j_n}(u_n(v))-\lambda_n)/T_n$ converges uniformly on $K$
to a continuous function, where $T_n\to+\infty$ and $\lambda_n$
are arbitrary. Put $D_n=\operatorname{osc}_K u_n$. After taking a
subsequence, either $D_n\to\infty$ or $D_n$ is bounded. We may assume
$D_n>0$, since constant functions have only constant uniform limits.
The ratio of the largest to the smallest absolute derivative of $u_n$
is at most $(bq/\ell)^2$.

If $D_n\to\infty$, the parameters corresponding to a consecutive pair
$k,k+1/2$ in the range, $k$ integral, differ by $O(1/D_n)$. Uniform
convergence and continuity imply $(A_{j_n}+1/2)/T_n\to0$. But
$D_n=O(A_{j_n})$, so the entire normalized oscillation tends to zero.

Suppose $D_n$ is bounded. We may pass to a subsequence such that
the functions
\[
 v\longmapsto \frac{u_n(v)-\min_K u_n}{D_n}
\]
converge uniformly to a strictly monotone function. Indeed the derivative
comparison supplies uniform upper and lower Lipschitz bounds and we
can fix the orientation. If the minimum distance of $u_n(K)$ to
$\mathbb Z$, divided by $D_n$, tends to infinity, the largest and
smallest distances to $\mathbb Z$ have ratio tending to one.
Otherwise, after a further subsequence there are integers $k_n$ such
that $(\min_K u_n-k_n)/D_n$ converges to a finite limit.
Only a bounded number of integers $k_n+i$ can be nearest to points of
$u_n(K)$. Pass to a further subsequence so each
$(k_n+i-\min_K u_n)/D_n$ has a limit in the extended real line.
Away from the finitely many preimages of the finite limits,
$\operatorname{dist}(u_n(v),\mathbb Z)/D_n$ tends to a finite
positive number for each fixed $v$. Hence at any two such parameters
the logarithms of the distances differ by a bounded amount.
Truncation at $-A_{j_n}$ preserves this bound. As $D_n$ is bounded,
the normalized limit is constant away from the exceptional points
and thus constant by continuity.

\subsection{Scope of the comparison}

No nonconstant path in $S$ can use a sequence of distinct components.
In any single component each lift about any fixed point avoided by
the path is bounded. In fact \eqref{eq:folded-lift} bounds its
oscillation by $3/2+\operatorname{osc}_{I_j}W_j$.
In particular no path here satisfies the infinite winding hypothesis
of \cite[Theorem~10]{Notes} or the divergent area condition of
\cite[Corollary~11]{Notes}. Every radial graph $p+rE(\varphi(r))$
in $S$, defined for $0<r\leq R$ with a continuous real lift
$\varphi$, has bounded $\varphi$. Consequently $r^2\varphi(r)\to0$
and the integral of $2r\varphi(r)$ converges absolutely at zero.
By \cite[Proposition~1.12]{Jandhyala} the graph completed at $p$ is
Liouville regular. Thus \cite[Theorem~1.13]{Jandhyala} cannot force
a square here, and the subpower bound in \cite[Lemma~14.3]{Jandhyala}
holds automatically on such graphs.

Nor can a path in $S$ meet the hypotheses
of \cite[Lemma~15.1]{Jandhyala}. If the lift is bounded, the
comparable-scale increment bound in that lemma bounds the duration of
every interval on which the nonincreasing comparison function drops
by at most a factor of two. This gives an exponential upper bound on
the comparison function by iteration, contrary to the hypothesis
of that lemma.

The same bounded-lift observation also deals with the bi-Lipschitz
models of \cite[Theorems~1.6, 1.7 and 1.10]{Jandhyala}. For clarity,
if $\Phi$ is a bi-Lipschitz homeomorphism of the plane, the direction
of $\Phi(rE(t))-\Phi(0)$ has a lift
$\sigma t+D(r,t)$ on $(0,\infty)\times\mathbb R$, where
$\sigma=\pm1$ by the degree of a homeomorphism and $D$ is periodic
in $t$ of period one. The oscillation of $D$ on
$[s,2s]\times\mathbb R$ is bounded independently of $s$.
Indeed one can work on a single period and join any two points by a
radial segment and a circular arc of total length $O(s)$, whose image
has length $O(s)$ and stays at distance at least a constant times $s$
from $\Phi(0)$. An $o(r)$ perturbation of the image changes the lift
on a sufficiently late tail by a bounded amount, up to one fixed
integer. A bounded lift of the resulting path therefore forces
bounded time in each interval of comparable radii, with a bound
depending only on the fixed ratio and the path. This contradicts
the long intervals $[T_n,2T_n]$ of comparable radii in Theorem~1.6.
For nonincreasing radii it forces exponential decay, excluding the
slow turns of Theorem~1.7 and the absence of an exponential upper bound
in Theorem~1.10. For an invertible linear model as in
\cite[Theorem~16.2]{Jandhyala}, $D$ is independent of the radius,
so the lift itself must be unbounded.

These comparisons concern the stated hypotheses of the cited results.
They leave open other uses of degree theory, including the general
separation principle of \cite[Lemma~13]{Notes}.
\section{Formal verification}\label{sec:lean}

The \href{\repo}{companion repository} contains a Lean~4.24.0
formalisation against Mathlib v4.24.0. The file \texttt{Statement.lean}
imports only Mathlib and states the two main results using the four
vertices $z+v,z-v,z+iv,z-iv$. The declarations
\texttt{AnnularPegs.finite} and \texttt{AnnularPegs.growth} in
\texttt{Solution.lean} prove these statements. The table gives the
corresponding results in \texttt{SquareResearch.Quill.AngularBand}.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical statement & Lean declaration\\
\midrule
Restriction to the prescribed annulus & \texttt{PathData.trim}\\
Theorem~\ref{thm:finite} & \texttt{finite\_crossings}\\
Theorem~\ref{thm:main} & \texttt{growth\_crossings}\\
Common choice of $M$ for $R=q^{-\alpha}$ & \texttt{joint\_criteria}\\
Corollary~\ref{cor:single} & \texttt{one\_crossing}\\
Specialisation to $f(t)=-1/t$ & \texttt{reciprocal\_crossing}\\
Corollary~\ref{cor:excursion} & \texttt{excursion}\\
Corollary~\ref{cor:integrable} & \texttt{either}, \texttt{integrable}, \texttt{nonintegrable}\\
\bottomrule
\end{tabular}
\end{center}

The functions in Lean are total, with the hypotheses restricted to the
intervals used in the argument. The definition \texttt{PathData.trace}
keeps just the visits with squared radius in $[\ell x,bx]$.
The conclusion \texttt{PathData.success} specifies a square on this
trace by a centre and a nonzero vector whose four quarter turns give
the vertices relative to that centre. It includes both inequalities
in \eqref{eq:size}. The sequence of paths can be assigned arbitrary
values at unused indices.

The formal proof differs in intermediate steps. For instance, it
derives the increment estimates using a one-sided bound in the
three-arc transfer and additional interval comparisons. The exposition
above uses the two-sided estimate to shorten the limit argument.
The fixed point argument in Lean uses a version of Sperner's lemma
adapted from the formalisation of Yoo \cite{Yoo}, which incorporates
work from the Tingley project \cite{Tingley}. The repository includes
source attribution, a dependency lock file and an axiom report.
The main declarations use only propositional extensionality, classical
choice and the quotient soundness axiom. The folded construction and
the literature comparisons in Section~\ref{sec:folded} are proved and
discussed here in ordinary mathematical prose. They lie outside the
formal verification.

\paragraph{Disclosure.}
Chendi Lin directed the project through prompts and selected this
result for release. OpenAI Codex developed the mathematical arguments,
wrote the manuscript and Lean proofs, searched the literature and
ran the checks. No independent human derivation or verification is
claimed. This version
is a public preprint. The formal checks apply to the stated Lean
declarations and do not certify historical priority.

\end{document}